\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.25in,textheight=9.0in,centering,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The half-Ruelle entropy bound on closed Anosov manifolds},pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\DeclareMathOperator{\supp}{supp}
\title{\vspace{-1.8em}\Large\bfseries The half-Ruelle entropy bound on closed Anosov manifolds}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 27, 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
On every closed Riemannian $d$-manifold with Anosov geodesic flow, each semiclassical measure of normalized Laplace quasimodes of width $o(h/|\log h|)$ has Kolmogorov--Sinai entropy at least half the mean sum of its positive Lyapunov exponents.
In particular, this proves the half-entropy conjecture of Anantharaman, Koch and Nonnenmacher for eigenfunctions in all dimensions.
The same bound holds in the absence of conjugate points if the Green bundles are continuous.
At residual width $ch/|\log h|$ the loss is at most $(d-1)c/4$, and the coefficient is optimal even among negatively curved metrics.
For unit-energy states averaged over $K|\log h|$ units of semiclassical time the sharp uniform loss is $(d-1)/(2K)$.
Both estimates follow from a bound for mixed states in terms of the trace distance to their evolution at a single fixed time.
\end{abstract}

\section{Introduction}

How much of the expansion of the geodesic flow must be visible in a high frequency eigenfunction?
For an invariant probability $\mu$ on the unit cotangent bundle $X=S^*M$, write
\[
 h_\mu=h_{\rm KS}(\mu,g^1),\qquad
 D_\mu=\int_X\sum_{\chi_j(x)>0}\chi_j(x)\,d\mu(x),
\]
where $g^t$ is the unit-speed geodesic flow and the Lyapunov exponents are counted with multiplicity.
Ruelle's inequality gives $h_\mu\le D_\mu$ \cite{Ru}.
For quantum limits the conjectured lower bound is $D_\mu/2$.
It appears in Anantharaman \cite[Conjecture~1.1.4]{A}, Anantharaman and Nonnenmacher \cite[(1.5)]{AN}, and Anantharaman, Koch and Nonnenmacher \cite[p.~6, (9)]{AKN}.

Let $(M,g)$ be a smooth closed Riemannian manifold of dimension $d\ge2$.
Use natural logarithms, put $n=d-1$, and set
\[
 H_h=-h^2\Delta_g,\qquad \Delta_g=\operatorname{div}\nabla,\qquad
 L=\log(1/h),\qquad U(t)=e^{-it(H_h-1)/(2h)} .
\]
All limits are along sequences $h\to0^+$ with the metric fixed.
We use complex $L^2(M,d\mathrm{vol}_g)$, with the inner product linear in the first variable.

\begin{theorem}\label{th:main}
Suppose that $g^t$ is Anosov. If $u_h\in\operatorname{Dom}(H_h)$ satisfies
\[
 \|u_h\|_2=1,\qquad \|(H_h-1)u_h\|_2=o(h/L),
\]
then every semiclassical measure $\mu$ of $u_h$ is an invariant probability on $X$ and
\begin{equation}\label{eq:1}
 h_\mu\ge \tfrac12 D_\mu
 =\tfrac12\int_X\log|\det(Dg^1_x|_{E^u_x})|\,d\mu(x).
\end{equation}
\end{theorem}

For an eigenfunction of $-\Delta_g$ with eigenvalue $\lambda^2$ take $h=\lambda^{-1}$.
The determinant formula follows from the multiplicative ergodic theorem.
Changing the density on the unstable bundle adds a coboundary to its logarithm.
The inequality concerns the whole measure, which may be nonergodic.
It gives no separate bound on each ergodic component.

\subsection{Time averages and the curvature hypothesis}

There is a finite-time form of the inequality in which the input can be an arbitrary state localized at unit energy.
For a bounded interval $I_h$ of positive length define
\[
 \mu_h^{I}(a)=\frac{1}{|I_h|}\int_{I_h}
 \langle Q(a)U(t)v_h,U(t)v_h\rangle\,dt,\qquad a\in C_c^\infty(T^*M),
\]
where $Q$ is a semiclassical quantization.
For a single state we use the same definition without the time average, at $t=0$.
On a manifold without conjugate points the unstable Green space is the limit of the spaces of normal Jacobi data at time zero of fields vanishing at time $-r$, as $r\to\infty$.
Time reversal defines the stable space. These spaces can intersect.

\begin{theorem}\label{th:average}
Suppose that the geodesic flow is Anosov, or more generally that $M$ has no conjugate points and its Green bundles are continuous.
Let $v_h\in\operatorname{Dom}(H_h)$ with $\|v_h\|_2=1$, $\|(H_h-1)v_h\|_2=o(1)$ and $|I_h|/L\to K\in(0,\infty]$.
Every limit $\mu$ of $\mu_h^{I}$ is an invariant probability on $X$ and
\begin{equation}\label{eq:average}
 h_\mu\ \ge\ \tfrac12 D_\mu-\frac{n}{2K}.
\end{equation}
Under either geometric hypothesis the quasimodes in Theorem~\ref{th:main} satisfy $h_\mu\ge D_\mu/2$.
In particular this holds on every closed manifold without focal points.
\end{theorem}

Indeed, for $u_h$ as in Theorem~\ref{th:main} and every fixed $K>0$, the spectral theorem gives
\begin{equation}\label{eq:2}
 \sup_{|t|\le KL}\|(U(t)-I)u_h\|
 \le \frac{KL}{2h}\|(H_h-1)u_h\|=o(1).
\end{equation}
The limit along a given subsequence is therefore the same for all the intervals $[0,KL]$.
Letting $K\to\infty$ in \eqref{eq:average} proves the quasimode assertion.
The coefficient $n/2$ of $1/K$ cannot be decreased, even in constant curvature (Section~\ref{sec:sharp}).

\subsection{A single time step}

Time averaging and spectral localization both produce states that change little under propagation.
The next result measures this change directly. A state $R_h$ is a positive trace class operator of trace one. We use trace distance $d_1(R,S)=\tfrac12\|R-S\|_1$, where $\|\cdot\|_1$ is the trace norm, and write $R_h(t)=U(t)R_h U(-t)$.
Localization at unit energy means that for each $\delta>0$,
\[
 \operatorname{Tr}\big(R_h\mathbf1_{\{|H_h-1|>\delta\}}\big)\longrightarrow0.
\]
A semiclassical measure is a limit of $a\mapsto\operatorname{Tr}(R_h Q(a))$.
For a measure invariant under $g^\tau$ alone, $D_\mu$ denotes the mean sum of positive exponents of this map divided by $\tau$.

\begin{theorem}\label{th:trace}
Under either geometric hypothesis of Theorem~\ref{th:average}, let $R_h$ be localized at unit energy.
Fix $\tau>0$. Along a subsequence defining a semiclassical measure $\mu$, suppose
\[
 r_\tau=\liminf_{h\to0}L\,d_1(R_h(\tau),R_h)<\infty .
\]
Then $\mu$ is a $g^\tau$-invariant probability on $X$ and
\begin{equation}\label{eq:trace}
 h_{\rm KS}(\mu,g^\tau)\ \ge\ \frac{\tau D_\mu}{2}-\frac{n r_\tau}{2}.
\end{equation}
The coefficient $n/2$ is optimal for each $\tau>0$.
\end{theorem}

This assertion only requires approximate return at the chosen step.
For example, the spectral phases of $U(\tau)$ on a pure state may lie in a short arc even when the energies occupy several disjoint intervals.

To recover Theorem~\ref{th:average}, let $R_h$ be the average of the rank-one projections onto $U(t)v_h$ for $t\in I_h$.
Cancellation on the overlap of the two intervals gives
$d_1(R_h(\tau),R_h)\le\tau/|I_h|$.
Thus the limit is invariant for every $\tau$ and \eqref{eq:trace} at $\tau=1$ gives \eqref{eq:average}.
In the example of Section~\ref{sec:sharp}, $K=1$, $D_\mu=n$ and $h_{\rm KS}(\mu,g^\tau)=0$, forcing $r_\tau=\tau$.

For a normalized $u_h\in\operatorname{Dom}(H_h)$ and any $e_h\to1$ real, put
$c=\liminf (L/h)\|(H_h-e_h)u_h\|$ along the subsequence defining $\mu$.
If $c<\infty$, the limit is flow invariant and
\begin{equation}\label{eq:cost}
 h_\mu\ge D_\mu/2-nc/4 .
\end{equation}
Indeed, pass to a subsequence attaining the liminf. For the projection onto $u_h$ the trace distance is
$\sqrt{1-|\langle U(\tau)u_h,u_h\rangle|^2}$, bounded by the distance of the two vectors after any scalar phase adjustment. Removing the phase at $e_h$ bounds this by $\tau\|(H_h-e_h)u_h\|/(2h)$.
This gives \eqref{eq:cost} and permits centering at the mean energy when it tends to one.
In each dimension the coefficient $n/4$ in \eqref{eq:cost} is optimal over closed negatively curved manifolds (Proposition~\ref{prop:opt}).
Here the metric is allowed to vary between examples. For a specified metric and limiting measure the least residual can be strictly larger than the lower bound from \eqref{eq:cost}, as in \cite{res,WP}.

\subsection{Previous results}

Anantharaman proved positivity of entropy for quantum limits of Anosov geodesic flows \cite{A}.
Anantharaman and Nonnenmacher obtained the half bound in constant negative curvature \cite[Theorem~1.2 and Remark~1.3]{AN}.
In our forward determinant convention the eigenfunction estimate of \cite[Theorem~4, (6)]{AKN} reads
\[
 h_\mu\ge D_\mu-\tfrac n2\lambda_{\max},\qquad
 \lambda_{\max}=\lim_{t\to\infty}t^{-1}\log\sup_{x\in X}\|Dg^t_x\|.
\]
Its difference from the conjectured bound is $(n\lambda_{\max}-D_\mu)/2$.
In dimension three, for instance, two expanding directions on the same orbit can have different exponents.
Rivi\`ere proved the half bound on Anosov surfaces \cite{R1} and on nonpositively curved surfaces \cite{R2}.
Anantharaman and Nonnenmacher asked about nonpositive curvature and, more broadly, absence of conjugate points \cite[Remark~1.4]{AN}.
The latter condition alone need not give continuous Green bundles \cite{BBB,GR}.

For time-dependent states in constant curvature, Anantharaman and Rivi\`ere proved an almost-everywhere entropy bound on energy shells for weak limits of Schr\"odinger evolutions \cite[Theorem~2.4 and Remark~2]{AR}.
Our time variable is semiclassical. In particular, the interval of length $KL$ corresponds to physical time $KhL$ for $e^{it\Delta_g/2}$.
Eswarathasan \cite{E} treats quasimodes supported in logarithmic spectral windows. The residual in \eqref{eq:cost} allows spectral tails.
For sharp costs of zero-entropy limits in special geometries and bounds using the ergodic decomposition in negative curvature, see Wu and Peng \cite{res,WP}.
Results on the support of quantum limits impose different constraints. On Anosov surfaces Dyatlov, Jin and Nonnenmacher proved full support \cite{DJN}.
A convex combination of Liouville measure and a periodic orbit measure has full support for every positive Liouville weight, however small its entropy.

For a survey of entropy and support bounds see Nonnenmacher \cite{N}.
For a different discrete system, Ferrari-Dominguez \cite{FD} proves a half bound for higher-dimensional quantum cat maps under a rational splitting hypothesis.

Our earlier paper \cite{neg} uses interpolation of ordered products to obtain \eqref{eq:1} in strictly negative curvature.
In constant curvature $-1$ a strict gain above half has been announced by Cohen and Dyatlov for surfaces \cite{CD} and is the subject of \cite{PW} in dimensions at least three.
The argument here uses neither a strict gain nor a rigidity assertion for equality.

\subsection{The two estimates behind the proof}

The geometric difficulty arises when a distance sphere contracts in some direction.
In negative curvature the map back to an earlier sphere is nonexpanding.
Bounding the inverse at each of $N$ successive steps by a fixed $C>1$ would cost $C^N$, leaving an error of $\log C$ per step after interpolation.
Instead, we compare the polar Jacobi matrix with the unstable matrix on every subinterval.
Each differentiated source travels to the endpoint by a single tensor map, even across intervening observations.
The radial oscillation then saves half a power of $h$ in the norm estimate.

The second difficulty is that the matrix elements of ordered products can have either sign or a complex phase.
We attach to each observation a translation on an auxiliary real line. Its displacement records a score, chosen so that the total weight of words carrying the origin past $(d-1)/2+\epsilon$ tends to zero.
From the images of the negative half-line we construct a bounded observable whose decrease in one step dominates the expected score divided by $L$.
Its spectral range controls the cost of replacing the propagated state by the initial one. This gives the linear dependence in \eqref{eq:trace}.

Sections~\ref{sec:strip}--\ref{sec:names} turn the word estimate into the entropy inequalities. We also give a direct proof for time averages by pairing an analytic family of ordered products with the freely propagated input.
Section~\ref{sec:example} illustrates the role of curvature, and Section~\ref{sec:green} supplies the word estimate for continuous Green bundles.
All covering arguments are made component by component.

\subsection{Semiclassical conventions and the word estimate}\label{sec:conventions}

We identify vectors and covectors by the metric.
On a fixed compact annulus of positive speeds write $(x,\rho)$ for the covector of unit direction $x\in X$ and length $\rho$.
The flow of $(|\xi|_g^2-1)/2$ is
\[
 \Phi^t(x,\rho)=(g^{\rho t}x,\rho).
\]

For the operator estimates fix chartwise semiclassical Weyl quantization $Q$.
Use a smooth square partition of unity, one factor on each side, symmetric kernel cutoffs near the diagonal and the density conjugations for functions.
Quantize the symbol in each chart with a spatial cutoff equal to one near the support of the chart factor.
Real symbols give self-adjoint operators. Each coefficient of the local expansion at a covector depends only on the symbol jet there.
This locality matters in Section~\ref{sec:lift}.
For a fixed test symbol, changing the quantization by $O_{2\to2}(h)$ leaves all the limiting measures unchanged.
Unless otherwise stated we use only the fixed-symbol calculus, sharp G{\aa}rding inequality, elliptic parametrices and smooth functional calculus as in \cite{Z}.

For the states of Theorem~\ref{th:trace}, sharp G{\aa}rding gives positivity of any limit. For $0\le\psi\le1$ smooth, compactly supported and one near 1,
$\operatorname{Tr}(R_h\psi(H_h))\to1$ by localization.
The principal symbol $\psi(|\xi|_g^2)$ and arbitrarily small choices of its support give mass one on $X$ and zero elsewhere, using such cutoffs also on larger compact sets.
Pass to a further subsequence attaining $r_\tau$. Fixed-time Egorov and
\[
 |\operatorname{Tr}((R_h(\tau)-R_h)Q(a))|\le 2d_1(R_h(\tau),R_h)\|Q(a)\|
\]
give $g^\tau$-invariance. For the averages in Theorem~\ref{th:average}, localization follows from the spectral theorem uniformly in the position of the interval.

For the remainder of this section assume that $g^t$ is Anosov. Let $\pi$ denote base projection.
We prove below that $d\pi:E^u_x\to x^\perp$ is an isomorphism, where $x^\perp$ denotes the perpendicular space in the base.
In the corresponding base density put
\[
 B_x(t)=d\pi\,Dg^t_x(d\pi|_{E^u_x})^{-1},\qquad
 j_t(x)=\log|\det B_x(t)|.
\]

Then $j$ is a continuous additive cocycle and $\int j_T\,d\mu=T D_\mu$ for $T=m\tau$, $m$ a positive integer, when $\mu$ is $g^\tau$-invariant.
Indeed $j_{m\tau}/m$ converges almost everywhere to the unstable exponent sum of $g^\tau$ and is uniformly bounded for fixed $\tau$.

Fix $0<b<\operatorname{inj}(M)/20$, a time $T>0$ and a finite family of nonzero smooth compactly supported symbols $0\le q_i\le1$ in the annulus.
For each $i$ assume there is a reference unit geodesic $c_i$ with
\[
 \pi\Phi^s(\supp q_i)\ \subset B(c_i(s),b)
 \qquad(0\le s\le T).
\]

Set
\begin{equation}\label{eq:3}
 Q_i=Q(q_i),\quad U=U(T),\quad
 J_i=\inf_{(x,\rho)\in\supp q_i}j_{\rho T}(x),\quad
 w_i=e^{-J_i/2}.
\end{equation}

In particular we allow individual $w_i>1$.
Let $P=\Psi(H_h)$, $0\le\Psi\le1$ smooth with compact support in a sufficiently small fixed neighborhood of 1.

\begin{proposition}[Dispersion along an itinerary]\label{prop:word}
Assume that $g^t$ is Anosov and use the chartwise quantization and tube data above.
For every $K,p>0$ there are $C,C_p,A,h_0>0$ such that for $0<h<h_0$, every integer $N\ge1$ with $NT\le KL$ and every word,
\begin{equation}\label{eq:4}
 \boxed{\displaystyle
 \|(U Q_{i_N})\cdots(U Q_{i_1})P\|_{2\to2}
 \ \le\ C (1+L)^A h^{-n/2}\prod_{a=1}^N w_{i_a} + C_p h^p .}
\end{equation}

The data in \eqref{eq:3} are independent of $K$ and $p$.
The constants may depend on these data, the cutoff, $K,p$ and the metric.
\end{proposition}

In particular, the exponent $n/2$ is independent of $K$.
The estimate also holds if $j$ in \eqref{eq:3} uses Sasaki volume on $E^u$.
In fact the change from the base convention is $b_1(g^t x)-b_1(x)$ with $b_1(x)=\tfrac12\log\det(I+U^u(x)^2)$ by the graph description in Section~2.1.
One changes density on the full segment in \eqref{eq:17} before applying the separate infima.

Anantharaman's estimate for spatial cutoffs \cite[Theorem~1.3.3 and \S3]{A} uses Jacobians for consecutive pairs of sets and allows a factor $(1+O(\epsilon))^N$.
For a phase-space version in scattering see Nonnenmacher and Zworski \cite[Proposition~6.3]{NZ}.
We follow the spherical representation and radial integration of Wu and Peng \cite[Proposition~3.1]{WP} in negative curvature.
Here the exponent $n/2$ determines the loss in \eqref{eq:average}.
The endpoint comparison below retains the weight for each prescribed phase-space tube without a fixed loss at each observation.

\section{A point source and the hyperbolic splitting}\label{sec:polar}

\subsection{Graphs over the base}

By Klingenberg's theorem a closed Riemannian manifold with Anosov geodesic flow has no conjugate points.
See Anosov \cite{Ano} and, for another proof and the history of the theorem, Assouline and Mazzucchelli \cite[Theorem~A(iii) and \S1]{AM}.
In particular the index form on compactly supported normal fields along any complete geodesic is nonnegative by the index lemma.
On the simply connected cover the exponential map at each point is a diffeomorphism.
Indeed it is nonsingular, and the pullback metric on the tangent space is complete by the radial distance estimate of the Gauss lemma and compactness of closed Euclidean balls. A complete local isometry onto the connected cover is a covering map, and the target is simply connected.
Thus $R_z(p)=\operatorname{dist}(z,p)$ is smooth for $p\ne z$ on that cover.

The contact form is invariant, so contraction in one time direction puts $E^s,E^u$ in the contact hyperplane.
There the differential of the flow acts on transverse Jacobi data $(J,J')$.
Preservation of the symplectic form and contraction make each subspace isotropic.
Their direct sum is the contact plane, so both are Lagrangian of dimension $n$.

We include the vertical transversality argument since a failure of this property would prevent us from using base determinants.
With the curvature convention $J''+R(J,\dot c)\dot c=0$, the index form is
\[
 I(V,Z)=\int_{\mathbb R}\big(\langle V',Z'\rangle
           -\langle R(V,\dot c)\dot c,Z\rangle\big)\,dt .
\]

If $(0,v)\in E^s$, take the corresponding field $J$ for $t\ge0$ and zero for $t<0$.
Multiply this field by a smooth cutoff $\theta_R$ equal to one on $[0,R]$ and zero after $R+1$, with derivative bounded independently of $R$.
The resulting continuous piecewise smooth field $V_R$ has
\[
 I(V_R,V_R)=\int_0^\infty |\theta'_R|^2|J|^2\,dt\longrightarrow0
\]
by integration by parts in the Jacobi equation and exponential decay.
Nonnegativity extends to these fields by $H^1$ approximation.
For every compactly supported smooth normal test field $Z$, Cauchy--Schwarz and integration by parts give
\[
 |I(V_R,Z)|^2\le I(V_R,V_R)I(Z,Z),\qquad
 I(V_R,Z)=-\langle v,Z(0)\rangle
\]
for $R$ beyond the support of $Z$.
Thus $v=0$.
Reversing the half-line proves the assertion for $E^u$.
Compactness and continuity give uniformly bounded inverse projections.
The two bundles are graphs of continuous symmetric operators $U^u,U^s$, with $U^u-U^s$ invertible by directness.
No positivity of either graph operator has been assumed.

\subsection{One comparison for the whole segment}

Fix a unit geodesic starting at $z$, and use parallel normal frames.
Write $B(t),D(t)$ for the unstable and stable base matrices from this origin.
Both start at $I$, with derivatives $U^u(0),U^s(0)$.
The graph property gives $B'=U^u(t) B,\ D'=U^s(t)D$.
Uniform hyperbolicity and the projection bounds give constants $C_0,\lambda>0$, uniform over all rays, such that
\begin{equation}\label{eq:5}
 \|B(u)B(t)^{-1}\|,\ \|D(t)D(u)^{-1}\|
       \le C_0e^{-\lambda(t-u)} \qquad (0\le u\le t).
\end{equation}

Here $t,u$ measure distance.
Let $A$ be the normal Jacobi matrix of polar coordinates, $A(0)=0,\ A'(0)=I$.
Uniqueness for the Jacobi equation gives the exact identity
\begin{equation}\label{eq:6}
 \begin{aligned}
 A(t)&=(B(t)-D(t))(U^u(0)-U^s(0))^{-1}\\
     &=C(t)B(t)(U^u(0)-U^s(0))^{-1},\qquad C(t)=I-D(t)B(t)^{-1}.
 \end{aligned}
\end{equation}

For every fixed $a>0$, $C,C^{-1}$ are bounded uniformly for $t\ge a$.
In fact $\|C(t)-I\|\le C_0^2e^{-2\lambda t}$, while on the remaining compact range invertibility follows from the absence of conjugate points and uniformity from compactness modulo the covering group.
Thus, for $a\le u\le t$,
\begin{equation}\label{eq:7}
 \begin{aligned}
 A(u)A(t)^{-1}&= C(u) B(u)B(t)^{-1} C(t)^{-1},\\
 \|A(u)A(t)^{-1}\|&\le C_a e^{-\lambda(t-u)},\\
 \log|\det(A(t)A(u)^{-1})|
   &= j_{t-u}(x_u)+\log|\det C(t)|-\log|\det C(u)|,
 \end{aligned}
\end{equation}
where $x_u$ is the projected unit ray at distance $u$.
These formulas preserve matrix order.
They apply to unequal expansion rates and twisting eigendirections.

Put $Y=\nabla R_z$ and identify $S=\nabla^2 R_z$ with a symmetric endomorphism.
Then $S$ kills $Y$ and on the normal space equals $A'A^{-1}$.
For example, differentiating the first expression in \eqref{eq:6} gives
\begin{equation}\label{eq:8}
 S(t)-U^u(t)=(U^u(t)-U^s(t))D(t)B(t)^{-1}C(t)^{-1}
                       =O_a(e^{-2\lambda t})
\end{equation}
on normal spaces.
This gives bounded Hessians and integrable shape error independent of any sign condition on curvature.

Write $F_s$ for distance-$s$ outward motion from $z$, and $x_p$ for the unit direction of that motion at $p$, projected to $X$.
The derivative of $F_{t-u}$ from radius $u$ to $t$ is $1\oplus A(t)A(u)^{-1}$ in radial and parallel normal frames.
In particular the inverse differential on each such interval has norm at most a common $C_a'\ge1$.
The transport factor at the endpoint is
\begin{equation}\label{eq:9}
 W_s(F_s p)=|\det dF_s(p)|^{-1/2}
     \le C_a' e^{-j_s(x_p)/2},\qquad s\ge0,\quad R_z(p)\ge a,
\end{equation}
increasing the constant if necessary.
The factor $W_s$ is bounded above uniformly even for partial segments, by \eqref{eq:5} and \eqref{eq:7}.
The determinant ratio in \eqref{eq:7} uses only two endpoints regardless of the number of intervening observations.
Applying a constant separately at every observation would lose this feature.

\paragraph{Local contraction in a scalar equation.}
For an illustration, take $B(t)=e^{t+2\sin t}$ and $u=B'/B=1+2\cos t$.
The coefficient $\kappa=-u'-u^2$ in $J''+\kappa J=0$ changes sign. A second solution $B(t)\int_t^\infty B(v)^{-2}\,dv$ is comparable to $e^{-t}$.
Yet the polar solution $A(t)=B(t)\int_0^t B(v)^{-2}\,dv$ satisfies
\[
 \frac{A'(\pi)}{A(\pi)}
 =-1+\frac{e^{-2\pi}}{\int_0^\pi B(v)^{-2}\,dv}<0 .
\]
Indeed the integral over $[0,1/6]$ alone is at least $1/(6e)$.
This example concerns the Jacobi equation along a ray.
It illustrates why we use the bound on subintervals in \eqref{eq:7} even when a short step contracts the polar length.

\section{Spatial derivatives along a ray}

When taking spatial derivatives we hold the pole fixed.
All estimates are uniform over poles, initial points a fixed distance from the pole, and initial frames.
We never differentiate the splitting with respect to its base point. A polynomial bound at each fixed derivative order is enough.

\subsection{An equation for covariant tensors}

For a covariant $m$-tensor $V$, put
\[
 (\mathcal S_m V)(v_1,\ldots,v_m)
 =\sum_{\nu=1}^m V(v_1,\ldots,Sv_\nu,\ldots,v_m),\qquad
 \mathcal S_0=0.
\]

The solution operator of $(\nabla_Y+\mathcal S_m)V=0$ from radius $u$ to $t$ evaluates the initial tensor on the inverse differential of $F_{t-u}$ in every slot.
Indeed one may test on vectors transported by $dF_{t-u}$, whose covariant derivatives along the ray are $S$ times those vectors.
Thus the norm of this operator, denoted by $G_m(t,u)$, is bounded by $(C_a')^m$ whenever $t\ge u\ge a$.
The operators compose exactly, including on mixed radial and normal slots.
We use the tensor norm induced by the metric, so that the norm bound follows from the norm of the tensor power of the inverse differential.

Apply this observation to the full ambient Hessian $S$.
The Riccati equation on all slots is
\[
 \nabla_Y S=-S^2-\mathcal R_Y,\qquad
 \mathcal R_Y(v,w)=\langle R(v,Y)Y,w\rangle .
\]

For $k\ge1$, $T_k=\nabla^k S$ satisfies
\begin{equation}\label{eq:10}
 (\nabla_Y+\mathcal S_{k+2})T_k=R_k,
\end{equation}
where $R_k$ is a sum of contractions involving $Y$, ambient curvature derivatives through order $k$, and $\nabla^j S$ for $j<k$.
To see all top-order terms, use the identity for any covariant tensor $V$
\[
 (\nabla_Y\nabla V)(v)
   =\nabla_v(\nabla_Y V)-\nabla_{Sv}V+
        (\mathrm{Rm}(Y,v)\cdot V).
\]

Here the curvature acts on the tensor slots and the derivative slot $v$ has been filled.
The first differentiation of $S^2$ contributes the two original slots, and the commutation contributes the new slot.
Differentiating \eqref{eq:10} again preserves these slots and adds one more.
Terms differentiating an existing coefficient $S$ in $\mathcal S_{k+2}$ involve strictly lower jets at the new order.
In $\nabla^k\mathcal R_Y$, a derivative of $Y$ of order $j\ge1$ costs at most $j-1$ derivatives of $S$.
This proves the asserted dependence by induction.

Curvature derivatives are bounded on the cover.
The initial jets on the sphere of radius $a$ are uniformly bounded by smoothness and compactness modulo deck transformations.
Starting with \eqref{eq:8} and applying variation of constants using $G_{k+2}$ gives, for every $k$,
\begin{equation}\label{eq:11}
 |\nabla^k S(p)|\le C_k(1+R_z(p))^{m_k}\qquad (R_z(p)\ge a).
\end{equation}

Indeed the integral of a polynomial bound for the lower terms is again polynomial.
This argument also treats mixed radial derivatives.
On the portion with initial radii in a fixed bounded interval, all positive spatial derivatives of $R_z$ therefore cost at most a polynomial in elapsed distance.

\subsection{Scalar transport, including jumps}

Write $\mathcal D=\partial_t+\rho\nabla_Y$, with time again measured in the Schr{\"o}dinger convention and $\rho$ fixed in the positive annulus.
Along the ray $p_t=F_{\rho t}p_0$ the homogeneous equation on $k$ slots uses $G_k(R_z(p_t),R_z(p_s))$.
If $\mathcal D f=f_*$ for a scalar $f$, the same commutation as above gives
\begin{equation}\label{eq:12}
 (\mathcal D+\rho\mathcal S_k)\nabla^k f
     =\nabla^k f_*+\mathcal L_k(f).
\end{equation}

Each term of $\mathcal L_k$ uses derivatives of $f$ of orders strictly below $k$, with coefficients polynomially bounded by \eqref{eq:11} when $a\le R_z(p_0)\le a_1<\infty$.
For $k=0$ it is zero.
This follows by differentiating once at a time and using the displayed commutation formula.

At observation instants allow jumps $f^+=m f^-+v$, $|m|\le1$.
At order $k$ the homogeneous jump is scalar multiplication by $m$, and the other terms are $\nabla^k v$ and derivatives of the multiplier times lower jets of $f^-$. A homogeneous solution across several intervals therefore evolves by \emph{one} $G_k$ times the product of those scalars.
On a time range $[0,t]$ a bound for the jet is $(C_a')^k$ times the sum of its initial norm, the integral of the norms of the inhomogeneous terms in \eqref{eq:12}, and the sum of the norms of the inhomogeneous jump terms.
This follows by inserting each source at its own time and propagating to the endpoint.
More explicitly, let $G(t,s)=G_k(R_z(p_t),R_z(p_s))$, and write
\[
 \mathcal U_k(t,s)=G(t,s)\prod_{s<\tau\le t}m_\tau(p_\tau)
\]
for transport between right limits, with the product over observation times.
If $b_k$ is the continuous source on the right of \eqref{eq:12} and $v_{k,\tau}$ the inhomogeneous jump, the value after time $t$ is
\[
 \nabla^k f(t^+)=\mathcal U_k(t,0)\nabla^k f(0^+)
  +\int_0^t\mathcal U_k(t,s)b_k(s)\,ds
  +\sum_{0<\tau\le t}\mathcal U_k(t,\tau)v_{k,\tau}.
\]
The initial jump is included in $f(0^+)$.
This formula requires no division by $m_\tau$ and remains valid when a multiplier vanishes.
There are at most $1+t/T$ observations.
In particular, polynomial bounds on the sources and multiplier derivatives give polynomial bounds on jets by induction.

On $R_z(p)>\rho t+a$ define $W(t,p)=W_{\rho t}(p)>0$ using \eqref{eq:9}, and $\ell=\log W$.
The Jacobian equation gives
\[
 \mathcal D\ell=-\rho\,\Delta_gR_z/2,\qquad \ell(0,\cdot)=0.
\]

By \eqref{eq:11}--\eqref{eq:12}, all fixed spatial derivatives of $\ell$ are polynomially bounded in $1+t$ along rays starting with $a<R_z(p_0)\le a_1$.
In particular derivatives of $W$ divided by $W$ are polynomially bounded.
This step incurs no small-denominator loss when the wave has spread.

\section{Proof of the word estimate}\label{sec:word}

\subsection{Decomposing the input once}

We decompose the input into a family of outgoing waves with two independent parameters, the pole direction and the speed. Keeping these separate will allow us to integrate in the speed at the end. The waves have the form
\[
 e^{i\rho R_{z(y)}(p)/h}c(p,y,\rho)
\]
in small injective patches.
As $y$ ranges over a bounded coordinate disk of dimension $d-1$, the pole $z(y)$ moves transversely to the central geodesic a short fixed distance behind the patch.
The smooth amplitude $c$ is compactly supported where $a<R_{z(y)}(p)<a_1$, with a fixed margin at both ends.
The support in the base fits in a ball of radius $b$.
These waves are defined in lifts of the patches and are extended by zero.

To justify this decomposition, use the operators
\[
 \mathcal T f(p)=(2\pi h)^{-d/2}
       \int e^{i\rho R_{z(y)}(p)/h}c(p,y,\rho)f(y,\rho)\,dy\,d\rho .
\]

The map $(y,\rho)\mapsto \rho\,d_p R_{z(y)}$ is a local diffeomorphism at the central point.
One may choose the pole disk on a small sphere centered at the central point, where the claim follows from polar coordinates and the length parameter.
Shrink the patches so the same holds, with injectivity, for the gradient averaged on the coordinate segment joining any two spatial points in the patch.
Indeed, on a convex parameter patch the derivative of the averaged map is uniformly close to a fixed invertible matrix, which gives a lower Lipschitz bound.
The kernel of $\mathcal T\mathcal T^*$ becomes a pseudodifferential kernel by using this averaged gradient as the momentum variable.
Its principal symbol is $|c|^2$ times a positive smooth Jacobian and density factor at the inverse parameter.
Thus $\mathcal T$ is uniformly bounded on $L^2$.
Choose finitely many patches whose elliptic regions cover the microsupport of $P$, contained in the compact set $\{|\xi|_g^2\in\supp\Psi\}$.
For any prescribed order $M_0$, a right parametrix $B_h$ for the sum of the $\mathcal T_\beta\mathcal T_\beta^*$ there gives
\begin{equation}\label{eq:13}
 P=\sum_\beta\mathcal T_\beta F_{\beta,h}+O_{2\to2}(h^{M_0}),
 \qquad F_{\beta,h}=\mathcal T_\beta^* B_h P,\qquad
 \sup_h\|F_{\beta,h}\|<\infty .
\end{equation}

In particular one integration and one normalization $h^{-d/2}$ suffice for a whole word.
No derivative in the parameters will be applied to $F_{\beta,h}u$.

\subsection{The formal expansion on the cover}

Fix $(y,\rho)$ and suppress the input normalization.
Use the single real phase
\[
 \varphi(t,p)=\rho R_{z(y)}(p)-t(\rho^2-1)/2 .
\]

It solves $\partial_t\varphi+(|d\varphi|^2-1)/2=0$.
Start the amplitude at $c$.
Up to order $m$ write the wave as
\[
       e^{i\varphi/h} W(t,p)\sum_{l=0}^m h^l f_l(t,p)
\]
with $f_0(0^-)=c$, $f_l(0^-)=0$ for $l>0$, before the first observation.
In the observation formulas, $d$ acts on the spatial variables alone.
Between observations substitution into $ih\partial_t-(H_h-1)/2$ gives
\begin{equation}\label{eq:14}
 \mathcal D f_l=\tfrac i2 W^{-1}\Delta_g(W f_{l-1}),\qquad f_{-1}=0.
\end{equation}

Indeed, for any smooth amplitude $a_0$ the eikonal equation gives
\[
 e^{-i\varphi/h}(ih\partial_t-(H_h-1)/2)(e^{i\varphi/h}a_0)
 = ih(\mathcal D+\rho\Delta_gR_z/2)a_0+(h^2/2)\Delta_g a_0.
\]

The first-order operator in parentheses kills $W$.
The right side of \eqref{eq:14} involves
\[
 W^{-1}\Delta_g(W f)=\Delta_g f+2\langle d\ell,df\rangle
                         +(\Delta_g\ell+|d\ell|^2)f .
\]

All its coefficients and their fixed spatial derivatives have polynomial bounds on the rays in question.

At $t=(r-1)T$, for $i=i_r$, the rule for the observation is
\begin{equation}\label{eq:15}
 f_l^+= q_i(p,d\varphi)\,f_l^-+
      \sum_{j=1}^l W^{-1}\mathcal B_{i,j,t}(W f_{l-j}^-).
\end{equation}

Here symbols are pulled back to the cover.
The differential operator $\mathcal B_{i,j,t}$ has order at most $2j$.
Its coefficients vanish outside $\{p:(p,d\varphi(t,p))\in\supp q_i\}$.
On the occupied shell $a+\rho t<R_z<a_1+\rho t$ and a fixed neighborhood of it bounded away from the pole, their fixed spatial derivatives have polynomial bounds in $1+t$.
These operators are the local coefficients of conjugation by the phase.
For a fixed quantization these coefficients are obtained by lifting its local chart kernels and summing their contributions on overlaps.

For clarity, in a chart the oscillatory kernel acting on an amplitude at $p'$, after removal of the output phase, has phase
\[
 (p-p')\cdot\xi+\varphi(t,p')-\varphi(t,p).
\]

Translate $\xi$ by the averaged spatial gradient of $\varphi$ on the segment.
This gives the fixed bilinear phase $(p-p')\cdot\eta$.
Taylor expansion by stationary phase at $(p',\eta)=(p,0)$ gives leading coefficient $q_i(p,d\varphi)$, and the $j$-th term differentiates the amplitude and the shifted kernel amplitude at most $2j$ times.
This proves the support statement, including derivatives of symbols.
We sum the principal terms from all overlapping charts before taking the modulus, so the leading multiplier is exactly $q_i(p,d\varphi)$.
Chart densities and diagonal cutoffs enter as smooth coefficients.
Uniform finite-order remainders cost finitely many spatial seminorms and powers of $1+t$, by \eqref{eq:11} and the bounded first derivative of the phase.
Kernel cutoffs may be taken sufficiently close to the diagonal that segments used near the wave support stay a fixed distance from the pole.

For an output point just outside the projected support, we use the same lift on a slightly larger ball and the smoothly extended zero amplitude.
The coefficient estimates for $W$ are only needed on the support of the amplitude.
More explicitly, the localizations in $p,p'$ can be made at a fixed scale smaller than the radial margin, using a uniformly bounded number of charts on the lifted ball. In the shifted variables the momentum support stays in a fixed compact set, since $|d\varphi|=\rho$. Derivatives of the averaged gradient involve only positive spatial derivatives of the phase, on radii between a fixed positive lower bound and $a_1+\rho t+O(1)$.
The remaining off-diagonal kernels are $O(h^\infty)$ in operator norm by integration by parts in momentum.
These arguments use the positive margin in the initial range of radii.

\subsection{Support of all orders}\label{sec:lift}

We first solve the equations on the cover along rays starting with $R_z>a$.
Coefficients are supported on rays starting in the initial compact support.
Indeed differentiation is local, the transport in \eqref{eq:14} follows those same rays, and no source in \eqref{eq:14} or \eqref{eq:15} can create support on a disjoint open set of initial points.
For the same reason every observed covector of a surviving ray belongs to the corresponding closed symbol support.
More formally, intersect the initial support successively with the closed preimages of these supports under the ray motion up to the observation times.
The support at any intermediate time is contained in the image of the latest such intersection.
This induction also works at zeros of the principal multiplier where a positive-order term survives.
Extension by zero across the domain boundary is smooth by the initial margin.

At each time the support for a fixed input patch and word projects injectively to $M$.
To see this, start with its one chosen lifted ball.
At each observation at most one lift of the next initial ball can meet the current ball, since distinct lifts of its center have distance at least $2\operatorname{inj}(M)>4b$.
If there is an intersection, lift the reference path with that initial center.
The reference path on the base is the same for every input parameter. All surviving rays stay in the corresponding lifted balls for the next interval, by continuity, uniqueness of a nearby lift and the tube hypothesis.
If there is no intersection the coefficients vanish.
This proves the assertion even if the allowed set of directions in a tube is disconnected.
The induction is on the balls, independently of whether any particular ray survives. Thus the lift at each step works simultaneously for all speeds and poles in the initial patch.
Enlarging the balls slightly preserves injectivity.
Equivalently one may descend the wave by summing over lifts, with at most one contribution on the support.
The Laplace operator is local under this descent, and \eqref{eq:15} gives precisely the local expansion downstairs.
No deck transformation count enters the estimates.

\subsection{Uniformity and truncation}

For each $l\ge0$ and each $k\ge0$,
\begin{equation}\label{eq:16}
 |\nabla^k f_l(t,p)|\le C_{l,k}(1+t)^{A_{l,k}}
\end{equation}
uniformly in the word, the parameters and the occupied rays, on both sides of every observation.
Induct first on $l$, proving all fixed orders $k$ in turn.
For $l=0$ the sources in \eqref{eq:14} and the sum in \eqref{eq:15} vanish.
Use \eqref{eq:12} with scalar jumps of modulus at most one.
For the induction step the spatial derivatives of the source in \eqref{eq:14} require at most $k+2$ derivatives at order $l-1$, and the differentiated sum in \eqref{eq:15} uses at most $k+2j$ derivatives at order $l-j$.
Derivatives of $W$ in these expressions occur divided by $W$.
Section~3.2 and the induction hypothesis therefore bound all these terms by polynomials.
At order $l$ itself the remaining inhomogeneous terms in \eqref{eq:12} and at the jumps use strictly fewer than $k$ derivatives.
The single homogeneous propagator estimate of Section~3.2 proves \eqref{eq:16}.
In this double induction there is no cycle of derivative losses.
At a fixed target $(l,k)$ all required pairs $(l',k')$ satisfy $2l'+k'\le 2l+k$.

Intermediate spatial seminorms of $W f_l$ are polynomially bounded by \eqref{eq:9}, \eqref{eq:16} and the bounds for $\ell$.
At the endpoint of a surviving ray, additivity over the successive distances $\rho T$ gives the sharper bound
\begin{equation}\label{eq:17}
 W(NT,p)\le C_a' e^{-j_{\rho NT}(x_0)/2}
       \le C_a'\prod_{r=1}^{N}w_{i_r} .
\end{equation}

Here $x_0$ is the initial unit direction of that ray.
The ray at time $(r-1)T$ has direction $g^{\rho(r-1)T}x_0$ and length $\rho$, and lies in $\supp q_{i_r}$.
The same weight multiplies every coefficient.
The final truncated wave has $L^2$ norm bounded by the product in \eqref{eq:17} times a polynomial in $1+NT$, since the projected volume is bounded.

At one observation, apply the fixed stationary phase expansion through order $m-l$ to the term with power $h^l$.
The total discarded $L^2$ norm is $O_m(h^{m+1}(1+NT)^{A_m})$.
On each free interval the equation error is $O_m(h^{m+2}(1+NT)^{A_m})$ in $L^2$ before dividing by $h$ in Duhamel's formula.
The support and seminorm estimates above justify both bounds on the compact base, uniformly in the input parameters.
Exact later free steps are unitary.
Sharp G{\aa}rding applied after composition with the adjoint gives $\|Q_i\|\le1+Ch$, uniformly over the finite family.
Telescoping with these \emph{exact} later steps costs at most $(1+Ch)^N$ times the sum of the errors.
This factor is bounded as $h\to0$ for $NT\le KL$.
Only the truncated coefficients must stay on the chosen lift.
No support restriction on the discarded errors enters this argument.

For the errors restore \eqref{eq:13} and use Cauchy--Schwarz on each bounded parameter domain.
The total error is at most
\[
 C_{m,K} h^{m+1-d/2}(1+L)^{A'_m}+O(h^{M_0}).
\]

Take $m+1-d/2>p$ and $M_0>p$.
The finite-order expansion gives no restriction on $K$.

\subsection{The radial integral}\label{sec:radial}

Fix a patch and $y$. For all $\rho$ the initial ball is the same, so the choice of lifted balls in Section~\ref{sec:lift} is common to all surviving parameters.
Write $t=NT$ and let $A_\rho(p)$ be the terminal amplitude $W\sum_{l=0}^m h^l f_l$.
For $k\le2$ we have
\[
 |\nabla^k A_\rho(p)|\le C(1+t)^A\prod_{r=1}^N w_{i_r}.
\]
Indeed, derivatives of $W$ retain a factor $W$, and every derivative of a coefficient is supported on the same closed set of rays as in \eqref{eq:17}.

Remove the normalization $(2\pi h)^{-d/2}$ for the moment and let $R_y:L^2(d\rho)\to L^2(M)$ have kernel $e^{i\varphi_\rho(t,p)/h}A_\rho(p)$.
As in \cite[\S3.4]{WP}, in the kernel of $R_y^*R_y$ the spatial phase satisfies
\[
 Y(\varphi_\rho-\varphi_{\rho'})=\rho-\rho',\qquad Y^*=-Y-\Delta_gR_z .
\]
The pole is fixed in this integration. Integrating twice by parts on the common lift, and using the absolute bound near the diagonal, gives
\[
 |(R_y^*R_y)(\rho',\rho)|
 \le C(1+t)^{A'}\Big(\prod_{r=1}^N w_{i_r}\Big)^2
                (1+|\rho-\rho'|/h)^{-2}.
\]
The amplitudes extend by zero inside a slightly larger injective ball. Its volume is bounded, and \eqref{eq:11} controls the coefficients from the adjoints.
The last factor integrates to at most $2h$ in either variable.
Schur's test thus saves $\sqrt h$ in $\|R_y\|$.
Cauchy--Schwarz in $y$, \eqref{eq:13} and the normalization give the first term of \eqref{eq:4}.
The discarded errors were already estimated absolutely, with the full input power $h^{-d/2}$.
This proves Proposition~\ref{prop:word}.\nobreak\hfill$\square$

\section{From ordered products to a mean score}\label{sec:strip}

Fix $T>0$ and the tube data of Section~\ref{sec:conventions}, with
$\sum_i q_i=\chi(\rho^2)$ for a smooth compactly supported $0\le\chi\le1$ equal to one near 1.
Take $\Psi=1$ near 1 supported in the interior of this plateau.
Use $P=\Psi(H_h)$ as before. Given real scores $s_i$ put
\[
 Q_s=\sum_i s_i Q_i,\qquad \sum_i e^{s_i}w_i\le1 .
\]
The second relation is the constraint on the scores. The exponent in front of the word estimate will be denoted by $\gamma$. More precisely, we allow $h^{-\gamma+o(1)}$ in place of $(1+L)^A h^{-n/2}$ in \eqref{eq:4}, uniformly over the indicated lengths and words, for each fixed $K,p>0$. We have $\gamma=n/2$ by Proposition~\ref{prop:word}.

\subsection{A bounded observable}

\begin{lemma}\label{lem:transfer}
Assume this word estimate with $\gamma\ge0$.
Let $E$ be the spectral projection of $H_h$ onto a fixed closed interval containing $1$ in its interior and contained in $\{\Psi=1\}$.
For each $a>\gamma$ and $K>0$ there are self-adjoint operators $B_h$ on $E L^2(M)$ such that, on this space,
\begin{equation}\label{eq:potential}
 \begin{aligned}
 -o(1)I &\le B_h\le (a+o(1))I,\\
 E Q_s E &\le L(B_h-U^*B_h U)+(aT/K+o(1))I .
 \end{aligned}
\end{equation}
Here $U=U(T)$, which preserves this space.
\end{lemma}

\begin{proof}
On $\mathcal H=L^2(\mathbb R;L^2(M))$ write $S_b f(x)=f(x-b)$ for translation in the real variable, and let spatial operators act pointwise.
Consider
\[
 V=(1+Ch)^{-1}\sum_i S_{s_i/L}\, U Q_i .
\]
We may take $C$ independent of $h$ so that $V$ is a contraction.
Indeed after Fourier transformation in $x$ the symbol following removal of $U$ and the scalar prefactor is $\sum_i e^{-i\xi s_i/L}q_i$.
Its modulus is at most one. All fixed spatial and momentum seminorms on $T^*M$ are uniform in $\xi$.
Compose with the adjoint and apply sharp G{\aa}rding.

Let $M_-,M_+$ denote multiplication by the indicators of $(-\infty,0)$ and $(a,\infty)$, respectively. Set $N=\lfloor KL/T\rfloor$.
For some $b>0$,
\begin{equation}\label{eq:cross}
 \max_{0\le k\le N}\|M_+ V^k P M_-\|=O(h^b).
\end{equation}
For $k=0$ the product vanishes. In the expansion for $k\ge1$ a word can contribute only if its sum of scores exceeds $aL$.
The sum of the products of its weights over such words is at most
$e^{-aL}(\sum_i e^{s_i}w_i)^k\le h^a$.
Thus the principal terms cost $h^{a-\gamma+o(1)}$.
If there are $m$ letters, all the errors together cost at most $C_p m^k h^p$.
Choose $p>1+(K/T)\log m$.

We next turn \eqref{eq:cross} into a one-step inequality.
The closed span of all images of the left half-line could contain vectors obtained with arbitrarily large coefficients. To keep control of those coefficients we use the positive operators
\[
 A_j=\sum_{k=0}^j (V^k P M_-)(V^k P M_-)^*,\qquad
 C_j=(I+L A_j)^{-1}\qquad(0\le j\le N).
\]
Then $0<C_j\le I$, and
\begin{equation}\label{eq:compare}
 V^* C_{j+1} V\le C_j\qquad (0\le j<N).
\end{equation}
In fact $V C_j^{-1}V^*\le C_{j+1}^{-1}$ by contractivity and the definition of $A_j$, so $C_{j+1}^{1/2}VC_j^{-1/2}$ is a contraction.

On the two half-lines we have, uniformly in $j$,
\[
 \|C_j P M_-\|\le L^{-1/2},\qquad
 \|(I-C_j)M_+\|\le L(j+1)O(h^b)=o(1).
\]
The first follows by sandwiching $L(PM_-)(PM_-)^*\le C_j^{-1}$ between two copies of $C_j$. For the second use $I-C_j=L A_j C_j$, estimate $M_+ A_j$ by \eqref{eq:cross} and take adjoints.

Choose a real $f\in C_c^\infty(\mathbb R)$ equal to one on $[0,a]$, and write $F u=f u$, $F_1u=f' u$.
Define $B_j$ on the spectral subspace by
\[
 \langle B_j u,u\rangle=\langle C_j Fu,Fu\rangle-\|M_+ f\|_2^2\|u\|^2 .
\]
Since $Pu=u$, the part of $Fu$ to the left of zero is killed up to $o(1)\|u\|$, and the part to the right of $a$ is fixed to the same accuracy.
The part on $[0,a]$ has squared norm $a\|u\|^2$. By self-adjointness the cross terms are $o(1)\|u\|^2$, so $-o(1)I\le B_j\le(a+o(1))I$.

For unit $u$ in this subspace, translation to first order gives in $\mathcal H$
\[
 VFu=F Uu-L^{-1}F_1 U Q_s u+O(L^{-2}+h).
\]
Indeed $\sum Q_i=\chi(H_h)+O(h)$ and $\chi(H_h)u=u$.
The remainder is uniform since the scores are fixed and $f''\in L^2$.
Also $(I-P)U Q_s u=O(h)$ by the fixed-symbol commutator estimate.
Thus the left part of $F_1U Q_s u$ contributes $o(1)$ after applying $C_{j+1}$, and the right part is unchanged up to $o(1)$.
There is no middle part, since $f'=0$ there. As $\int_a^\infty f'f=-1/2$, we obtain
\[
 \langle C_{j+1}VFu,VFu\rangle
 =\langle C_{j+1}F Uu,F Uu\rangle
   +L^{-1}\langle Q_su,u\rangle+o(L^{-1}).
\]
In particular the half-line errors used to compute the cross term are multiplied by $L^{-1}$. No such error is incurred in the leading quadratic form.

By \eqref{eq:compare},
$L^{-1} E Q_s E\le B_j-U^*B_{j+1}U+o(L^{-1})I$.
Average over $0\le j<N$ and take $B_h=N^{-1}\sum_{j<N} B_j$.
The endpoint term is $U^*(B_0-B_N)U/N\le(a+o(1))I/N$.
Since $L/N\to T/K$, this proves \eqref{eq:potential}.
\end{proof}

\subsection{Approximate return}

Use the subsequence attaining $r_\tau$ in Theorem~\ref{th:trace}. For a fixed integer $m\ge1$ put $T=m\tau$.
Set $\alpha_i=\int_X q_i\,d\mu$ and $D_h=E R_h E$.
The numbers $\alpha_i$ form a probability vector.
Localization gives $\|D_h-R_h\|_1=o(1)$ by factoring through $R_h^{1/2}$ and applying Hilbert--Schmidt Cauchy--Schwarz to the two discarded terms.
At the scale $1/L$ we instead use the exact compression
\[
 D_h-U D_h U^*=E(R_h-R_h(T))E .
\]
This operator has trace zero and trace norm at most $2m\,d_1(R_h(\tau),R_h)$ by telescoping.
Test \eqref{eq:potential} against $D_h$, subtracting $(a/2)I$ from $B_h$ in the difference.
It follows that $\sum_i\alpha_i s_i\le a m r_\tau+aT/K$.
Let $K\to\infty$ and then $a\downarrow\gamma$. Thus
\begin{equation}\label{eq:18}
 \sum_i\alpha_i s_i\le \gamma m r_\tau .
\end{equation}
Only the compressed difference was multiplied by $L$. No rate of energy localization was required.

For a strictly positive probability vector $p$ choose $s_i=\log p_i-\log w_i$.
The constraint holds with equality. Let $p$ approach $\alpha$ along the segment from the uniform distribution. With $0\log0=0$ we get
\begin{equation}\label{eq:21}
 \tfrac12\sum_i\alpha_i J_i
 \le H(\alpha)+\gamma m r_\tau,\qquad
 H(\alpha)=-\sum_i\alpha_i\log\alpha_i .
\end{equation}

\subsection{A direct argument for interval averages}\label{sec:alt}

For comparison, the bound \eqref{eq:21} for the averages of Theorem~\ref{th:average}, with $\tau=1$ and $r_1$ replaced by $1/K$, also follows by scalar interpolation.
This argument explains how to recover the moving state from a sum of complex amplitudes.

For $K$ finite replace $I_h$ by $[a_h,a_h+KL]$ with the same left endpoint, changing bounded averages by $o(1)$.
Take $T=m$, $N=\lfloor KL/T\rfloor$ and $v(r)=U(a_h+r)v_h$.
Define
\[
 V_h(z)=U\sum_i e^{zs_i}Q_i,\qquad
 \mathcal F_h(z)=\frac1T\int_0^T
 \langle V_h(z)^N P v(r),U^N v(r)\rangle\,dr .
\]
This entire function is bounded on $0\le\Re z\le1$ for fixed $h$.
As in the contraction estimate above, $\|V_h(iy)\|\le1+Ch$ uniformly in $y$, so $|\mathcal F_h(iy)|\le1+o(1)$.
At $1+iy$ use the word bound to get
\[
 |\mathcal F_h(1+iy)|\le
 h^{-\gamma+o(1)}\Big(\sum_i e^{s_i}w_i\Big)^N+
 C_p h^p\Big(\sum_i e^{s_i}\Big)^N.
\]
Choose $p>1+(K/T)\max(0,\log\sum_i e^{s_i})$.
For $0<\sigma\le1$, the three-lines theorem and $L/N\to T/K$ give
\begin{equation}\label{eq:19}
 \limsup_{h\to0}|\mathcal F_h(\sigma/N)|\le e^{\sigma\gamma T/K}.
\end{equation}

Write $V_0=V_h(0)=U\chi(H_h)+O(h)$ in operator norm.
Replacing it by $U\chi(H_h)$ in powers up to $N$ costs $O(Nh(1+Ch)^N)=o(1)$.
The spectral mass outside the common plateau of $\Psi,\chi$ is $o(1)$ uniformly in $r$, and both cutoffs are contractions. Thus
\[
 V_0^j P v(r)=U^j v(r)+o(1),\qquad
 (V_0^*)^{N-j} U^N v(r)=U^j v(r)+o(1)
 \quad(0\le j\le N)
\]
in norm. Hence $\mathcal F_h(0)\to1$.
In each summand of the derivative, move the powers to the left of the insertion $UQ_s$ to the second slot.
The freely propagated vector cancels the remaining free evolution, giving
\begin{equation}\label{eq:20}
 \begin{aligned}
 \frac{\mathcal F'_h(0)}{N}
 &=\frac1{NT}\sum_{j=0}^{N-1}\int_0^T
        \langle Q_s U^j v(r),U^j v(r)\rangle\,dr+o(1)\\
 &=\frac1{NT}\int_{a_h}^{a_h+NT}
        \langle Q_s U(t)v_h,U(t)v_h\rangle\,dt+o(1).
 \end{aligned}
\end{equation}
The omitted interval has length less than $T$.
For $0\le z\le1/N$, $\|V_h(z)\|\le1+Ch+C'z$ and the first two derivatives have bounded norms.
The $N$ single and $N(N-1)$ double insertions therefore give $|\mathcal F_h''(z)|\le C''N^2$.
Taking real parts in Taylor's formula at $\sigma/N$ and using \eqref{eq:19} bounds the limsup of the real average in \eqref{eq:20} by $(e^{\sigma\gamma T/K}-1)/\sigma+O(\sigma)$.
Let $\sigma\downarrow0$ to obtain $\sum_i\alpha_i s_i\le\gamma T/K$.
The estimates are uniform in the left endpoint. If $|I_h|/L\to\infty$, average this bound over consecutive intervals of length $K_0L$ for fixed $K_0>0$, discarding a remainder of relative length $o(1)$, and then let $K_0\to\infty$.

\section{Finite coding and passage to entropy}\label{sec:names}

\subsection{From smooth observations to a partition}

Fix $\tau$ and $\mu$ as in Theorem~\ref{th:trace}, and put $h_\tau=h_{\rm KS}(\mu,g^\tau)$.
For $\eta>0$ choose a finite Borel partition $\mathcal A$ of $X$ with $\mu$-null boundaries so fine that for $x,x'$ in the closure of a common atom
\[
 \sup_{0\le t\le\tau}d(\pi g^t x,\pi g^t x')<b/4,\qquad
 |j_\tau(x)-j_\tau(x')|<\eta .
\]
Take successive differences of a finite cover by small balls with null boundaries.
For each atom $C$, called a name, of $\bigvee_{r=0}^{m-1}g^{-r\tau}\mathcal A$, the same base comparison holds up to $T=m\tau$ and the oscillation of $j_T$ on $\overline C$ is at most $m\eta$.
Invariance gives null name boundaries.
By the entropy rate of this finite partition, for all sufficiently large $m$,
\begin{equation}\label{eq:22}
 H((\mu(C))_C)\le m(h_\tau+\eta).
\end{equation}
No generating partition is required.

Keep all nonempty names, including those of zero mass.
For fixed $m$, thicken each $\overline C$ by a common radius $\delta>0$ and choose a smooth nonnegative partition of unity $(a_C)$ subordinate to these neighborhoods.
Outside the union of name boundaries only one closed name contains the point.
Thus $a_C\to\mathbf1_C$ almost everywhere as $\delta\downarrow0$.

Set $q_C(x,\rho)=a_C(x)\chi(\rho^2)$.
For small enough $\delta$ and a sufficiently narrow common radial cutoff these symbols satisfy the tube condition and
\[
 J_C\ge j_T(x)-2m\eta\qquad\text{whenever }a_C(x)>0 .
\]
Indeed take a reference direction in $C$. The base comparison has a strict margin, and changing the speed adds at most $T|\rho-1|$ to the displacement.
By continuity the two enlargements together can be made to cost at most another $m\eta$ in the oscillation estimate.
Drop identically zero functions and pad the probability vector by zeros when taking limits.
Additivity and invariance give $\sum_C\alpha_C J_C\ge TD_\mu-2m\eta$.
Apply \eqref{eq:21} for each fixed choice of symbols and only then let $\delta\downarrow0$.
Continuity of entropy on the fixed finite simplex and \eqref{eq:22} give
\[
 \tfrac12 TD_\mu-m\eta\le H((\mu(C))_C)+\tfrac n2 m r_\tau
 \le m(h_\tau+\eta)+\tfrac n2 m r_\tau .
\]
Divide by $m$ and let $\eta\downarrow0$.
This proves \eqref{eq:trace} and hence Theorems~\ref{th:main} and~\ref{th:average} in the Anosov case.

\subsection{The coefficient of the time loss}\label{sec:sharp}

Let $\Gamma\subset X$ be a periodic orbit and let $b_\Gamma$ be its largest Lyapunov exponent, counting also the zero flow exponent.
Take $v_h$ to be a normalized cutoff Gaussian of width $\sqrt h$ centered at a point of $\Gamma$ in local coordinates and modulated by its covector.
For $0<K<\infty$ with $K b_\Gamma\le1$, the averages on $[-KL/2,KL/2]$ tend to the orbit probability.
In curvature $-1$ we have $b_\Gamma=1$, $D_\mu=n$ and $h_\mu=0$ for this limit.
This proves sharpness in \eqref{eq:average} at $K=1$.
Rescaling to curvature $-K^{-2}$ gives $b_\Gamma=1/K$ and $D_\mu=n/K$, hence equality at any prescribed finite $K>0$.

We give a fixed-time proof of the localization assertion. Compare the packet construction in \cite[\S7.1]{WP}.
Fix a smooth auxiliary metric on $T^*M$ and $\beta>b_\Gamma$.
For a sufficiently large fixed multiple $s$ of the period,
$\|D\Phi^{\pm s}\|\le e^{\beta s}$ in a neighborhood of $\Gamma$.
Indeed the two monodromy matrices have the same spectral radius by symplecticity.
The radial and flow plane contributes only a shear.
Apply the spectral radius formula to powers, use bounded conjugacies along the orbit, then shrink the neighborhood by continuity.

Let $r$ be distance to $\Gamma$ in this metric.
Choose $F$ equal to $r^2$ near $\Gamma$, smoothly capped at a small positive constant inside this neighborhood and constant elsewhere.
Take the cap to be nondecreasing and concave as a function of $r^2$.
Following the shortest segment to $\Gamma$ gives $r(\Phi^{\pm s}z)\le e^{\beta s}r(z)$ wherever the cap is not constant.
Consequently
\[
 F\circ\Phi^{\pm s}\le e^{2\beta s} F,\qquad
 F\circ\Phi^\tau\le C_s F\quad (|\tau|\le s).
\]
Extend $Q$ by constants using $Q(1)=I$.
For $m(t)=\langle Q(F)U(t)v_h,U(t)v_h\rangle$, fixed-time Egorov and sharp G{\aa}rding give
\[
 m(t\pm s)\le e^{2\beta s}m(t)+O_s(h),\qquad
 m(\tau)\le C_s m(0)+O_s(h)\quad (|\tau|\le s).
\]
The Gaussian has $m(0)=O(h)$ by the quadratic vanishing of $F$, and $\|(H_h-1)v_h\|=O(\sqrt h)$ by direct differentiation.
Iteration gives $m(t)\le C_\beta h e^{2\beta|t|}$.

For $0<\delta<1$, choose $\beta$ with $\beta(1-\delta)K<1$.
On the concentric interval of relative length $1-\delta$ the upper bound is $o(1)$.
Every limit of the averages on this shorter interval is therefore supported on $\Gamma$ and is invariant, hence is the orbit probability.
The remaining relative length is $\delta$. Let $\delta\downarrow0$ to conclude.

\subsection{The coefficient of the spectral residual}\label{sec:pure}

We show that $n/4$ in \eqref{eq:cost} is optimal uniformly over the metrics in each dimension.
The example needs two rates of expansion.
We adapt the two-orbit construction of \cite[\S7.4]{WP}, placing a short stretch of fast expansion at the maximum of a long time profile.
The relevant one-dimensional inequality is $\|F\|_\infty^2\le\|F\|_2\|F'\|_2$, obtained by integrating $(|F|^2)'$ on both sides of the maximum.
Its exponential extremizer determines the coefficient.

\begin{proposition}\label{prop:opt}
For every $d\ge2$ and $\epsilon>0$ there exists a closed connected negatively curved $d$-manifold supporting a sequence of normalized smooth states with semiclassical measure $\mu$ such that
\[
 h_\mu=0,\qquad D_\mu>0,\qquad
 \limsup_{h\to0}\frac Lh\|(H_h-1)u_h\|<(2+\epsilon)D_\mu/n .
\]
\end{proposition}

\begin{proof}
Choose $0<b<1$, $R>b/2$ and a real $F\in C_c^\infty(-R,R)$ with $\|F\|_2=1$ so that
\[
 p=\int_{-b/2}^{b/2}|F(v)|^2\,dv,\qquad 2\|F'\|_2<(2+\epsilon)p .
\]
Indeed $\sqrt\alpha\exp(-\alpha |v|)$ gives $p=1-e^{-\alpha b}$ and $\|F'\|_2=\alpha$.
Take $b$ close to one, then $\alpha>0$ small, and approximate in $H^1(\mathbb R)$.
Choose $\beta_f>1$ and $\beta_s>0$ with
\[
 b\beta_f+(2R-b)\beta_s<1 .
\]

\paragraph{Two periodic orbits.}
Start with a closed real hyperbolic manifold having two disjoint simple closed geodesics.
To obtain one in any dimension, take a shortest closed geodesic in a closed real hyperbolic manifold and pass to a finite regular cover in which its inverse image has at least two components.
Indeed the geodesic is simple, and the fundamental group has a finite nonabelian quotient by Mal'cev's residual finiteness theorem for finitely generated linear groups, applied to a nontrivial commutator.
The image of the cyclic subgroup is proper in this quotient, as required.

Leave the metric unchanged near the first geodesic, with oriented orbit $\Gamma_f$.
In a tube around the second replace the axial factor $\cosh r$ in
\[
 dr^2+\sinh^2 r\,d\omega^2+\cosh^2 r\,dt^2
\]
by $w(r)=\cosh r+(1-\lambda^2)\int_r^\infty x\theta(x)\,dx$.
Here $0<\lambda<\min(1,\beta_s)$ and $\theta$ is smooth, nonincreasing, equal to one near zero and supported strictly inside the tube.
The angular term is absent in dimension two.
The modification respects the normal holonomy and is smooth at the axis.
We have $w''\ge\lambda^2$ and $w'(0)=0$.
The normal disk is hyperbolic and the curvatures of planes containing the axial direction are given by $-\nabla^2w/w$ on unit disk vectors.
The Hessian has eigenvalues $w''$ and, in angular directions, $w'\coth r$.
The curvature operator splits into these mixed directions and the disk directions, so all curvatures are negative.
The axis remains geodesic. Along its oriented orbit $\Gamma_s$ all positive exponents equal $\lambda/\sqrt{w(0)}<\beta_s$ by the Jacobi equation, while those on $\Gamma_f$ equal one.
Fix this metric.

\paragraph{Tracking the two rates.}
There are $z_h\in X$ for which $g^t z_h$ approaches $\Gamma_f$ for $|t|<bL/2$ and $\Gamma_s$ for $bL/2<|t|\le RL$.
Precisely, for any fixed neighborhoods the indicated inclusions hold except where $\big||t|-bL/2\big|\le C$ with $C$ independent of $h$.
Take one orbit asymptotic in the past to $\Gamma_s$ and in the future to $\Gamma_f$, and a second with the roles reversed.
They are obtained on the negatively curved universal cover by joining the corresponding distinct endpoints at infinity of lifted axes.
Rays to a common endpoint are asymptotic after a constant time shift.
Advance the first orbit by $bL/2+O(1)$ and move the second back by $bL/2+O(1)$ so that both points approach the same point of $\Gamma_f$, using its period.
Local product structure \cite{CS} gives $z_h$ following the first point in the past and the second in the future with uniform error $o(1)$ and a time shift $o(1)$ on one side.

For the Gaussian $v_h$ centered at $z_h$ and every fixed smooth compact symbol $a$ we claim
\[
 \sup_{|t|\le RL}\big|\langle Q(a)U(t)v_h,U(t)v_h\rangle-a(g^t z_h)\big|=o(1).
\]
Use the capped squared distance of Section~\ref{sec:sharp}, now to the moving point $g^t z_h$.
All these functions have uniform symbol bounds and a common constant outside a compact set.
Take a large fixed step $s$ with $\|D\Phi^{\pm s}\|<e^{\beta_i s}$ near each $\Gamma_i$, $i=f,s$, allowing bounded remainders of periods in the spectral radius argument.
Shrink the neighborhoods and the cap radius so the shortest segments from the center within the uncapped region stay in the derivative neighborhood.
In a step starting there, distance to the new center is therefore controlled by $e^{\beta_i s}$ times the old distance, up to the cap.
At the bounded number of transition steps and at any last fractional step use a fixed larger factor.
The same Egorov recurrence, starting at $O(h)$, now bounds the mean capped square by
\[
 O\big(h(1+L)\exp\{[b\beta_f+(2R-b)\beta_s]L\}\big)=o(1)
\]
in either time direction, by counting at most $bL/(2s)+O(1)$ fast steps and $(R-b/2)L/s+O(1)$ slow steps.
The squared symbol difference is bounded by a constant times the capped square, proving the claim by the fixed-symbol calculus and Cauchy--Schwarz.

\paragraph{Choosing the energy.}
Put $A=(H_h-1)/2$ and
\[
 V(E)=(2\pi hL)^{-1/2}\int F(t/L)e^{itE/h}U(t)v_h\,dt .
\]
By Plancherel $d\mathbb P(E)=\|V(E)\|^2\,dE$ is a probability. Write $u_E=V(E)/\|V(E)\|$ where defined.
Integration by parts replaces $F$ by $-ihF'/L$ for $(A-E)V(E)$, whence
\[
 \int (L/h)^2\|(A-E)u_E\|^2\,d\mathbb P=\|F'\|_2^2,\qquad
 \int E^2\,d\mathbb P=O(h).
\]
For the second estimate use also $\int\|A V(E)\|^2\,dE=\|Av_h\|^2=O(h)$.

Choose $a_f,a_0\in C_c^\infty(T^*M)$ with $a_f=1$ near $\Gamma_f$ and $a_f=0$ near $\Gamma_s$. Take $a_0$ vanishing on the two orbits and strictly positive elsewhere on $X$.
Put $p_E=\|Q(a_f)u_E\|^2$.
Plancherel applied after the two quantizations and the tracking estimate give
\[
 \int p_E\,d\mathbb P\longrightarrow p,\qquad
 \int\|Q(a_0)u_E\|^2\,d\mathbb P\longrightarrow0 .
\]
Indeed the transition times for any fixed neighborhoods have bounded length.
Restrict to $|E|+\|Q(a_0)u_E\|\le\delta_h$, where $\delta_h\downarrow0$ slowly enough to discard probability $o(1)$.
Since $p_E$ is bounded, Cauchy--Schwarz and the strict profile inequality give, for some fixed $\eta>0$, a retained $E=E_h$ with
\[
 2(L/h)\|(A-E)u_E\|\le (2+\epsilon)p_E-\eta .
\]
Otherwise integration on the retained set contradicts $2\|F'\|_2<(2+\epsilon)p$ for $\eta$ small.

Replace $h$ by $\tilde h=h/\sqrt{1+2E_h}$.
Then $H_{\tilde h}-1=2(A-E_h)/(1+2E_h)$, and the scaled residual changes from the left side above by a factor $1+o(1)$.
Fixed compact symbol tests have the same limits, by rescaling the covariable by $\tilde h/h\to1$.
Pass to a convergent subsequence. The residual bound gives flow invariance, and the $a_0$ test puts the limit on the two orbits.
Thus $h_\mu=0$ and $p_E\to\mu(\Gamma_f)\le D_\mu/n$.
The fixed margin $\eta$ proves the assertion. In particular a uniform loss $C c$ in \eqref{eq:cost} would require $C\ge n/(4+2\epsilon)$ for every $\epsilon>0$.
\end{proof}

\section{Metrics with both curvature signs}\label{sec:example}

The distinction between negative curvature and the Anosov condition can be seen by a local change of metric.
For the history of examples with positive curvature somewhere, see Chen, Erchenko and Gogolev \cite[\S1]{CEG}.
We give a direct argument that also works in higher dimensions.

On any closed real hyperbolic $d$-manifold with metric $g_0$ of curvature $-1$, fix a point $o$, let $r=d_{g_0}(o,\cdot)$, and choose a smooth cutoff $\beta$ identically one near zero, supported in $[0,1)$ on the nonnegative axis.
For small $\varepsilon>0$ put
\[
   v_\varepsilon=-r^2\beta(r/\varepsilon),\qquad
   g_\varepsilon=e^{2v_\varepsilon}g_0.
\]

Use the zero extension outside the normal ball.
At $o$, $v_\varepsilon=dv_\varepsilon=0$ and $\nabla^2 v_\varepsilon=-2g_0$.
The conformal curvature formula gives $-1+2+2=3$ for every two-plane there.
Outside the ball the curvature is $-1$.
The metrics converge in $C^1$, with second derivatives uniformly bounded, so their curvatures are uniformly bounded.

For each unit $g_\varepsilon$-geodesic segment of duration one, the time spent inside the ball is $o(1)$ uniformly as $\varepsilon\to0$.
Otherwise choose a violating sequence with convergent initial data.
Its geodesics converge on the unit interval to a unit $g_0$-geodesic, since the geodesic vector fields converge uniformly on the relevant compact set to a smooth vector field.
The limiting segment visits $o$ only at isolated times.
The indicator of being in the shrinking ball tends to zero almost everywhere.
Dominated convergence contradicts the assumed lower bound on residence time.

In a parallel $g_\varepsilon$-orthonormal normal frame the curvature matrix consequently differs from $-I$ by $o(1)$ in $L^1[0,1]$ uniformly.
Variation of constants for the first-order Jacobi system gives the time-one matrix in coordinates $(J+J',J-J')$ as
\[
  \begin{pmatrix}eI&0\\0&e^{-1}I\end{pmatrix}+o(1)
\]
uniformly.
To see hyperbolicity directly, write the blocks as $P,Q,R,S$ in row order.
The graph of a map $Z$ from the first coordinate to the second, $\|Z\|\le1/2$, goes to the graph of
\[
 \mathcal G(Z)=(R+SZ)(P+QZ)^{-1}.
\]

For small $\varepsilon$ this preserves the ball and has Lipschitz constant at most $e^{-2}+o(1)<1$, by the difference formula
\[
 \mathcal G(Z)-\mathcal G(Z')
   =(S-\mathcal G(Z')Q)(Z-Z')(P+QZ)^{-1}.
\]

Parallel identifications are isometries.
The induced contraction on continuous sections over the inverse time-one map gives an invariant graph expanding in its first coordinate by at least $e-o(1)>1$.
Applying the inverse construction with coordinates exchanged gives a complementary contracting graph.
These graphs are the spaces in the contact plane contracting exponentially under negative and positive integer times respectively, hence invariant under every flow time by commutation and boundedness at fixed times.
The flow direction supplies the center.
Thus $g_\varepsilon$ is Anosov for every sufficiently small fixed $\varepsilon>0$.
We may apply Theorem~\ref{th:main} to each such metric separately, holding $\varepsilon$ fixed as $h\to0$.

\section{Beyond uniform hyperbolicity}\label{sec:green}

We prove Theorems~\ref{th:average} and~\ref{th:trace} under the second hypothesis of Theorem~\ref{th:average}.
The simplest example to bear in mind is a product of a hyperbolic manifold with a circle.
Some polar Jacobi fields grow only linearly, and the stable and unstable graphs need not be transverse.
The difference of the two graph operators in \eqref{eq:6} can therefore be singular.
We use one Green graph and a positive integral in place of that difference.

\subsection{Jacobi fields from the past}

Assume for now only that there are no conjugate points.
Along a unit geodesic with initial direction $x$, let $U_r(x)v$ be the derivative at zero of the normal Jacobi field with values zero at $-r$ and $v$ at zero.
The maps $U_r$ are smooth symmetric endomorphisms.
Their quadratic forms are the minima of the index form on $[-r,0]$ with these boundary values, by integration by parts and the index lemma.
Extending competitors by zero shows that $U_r$ decreases in the order of quadratic forms.
Appending a field decreasing linearly in a parallel frame from $v$ at zero to zero at 1 gives a lower bound $-C|v|^2$ by nonnegativity of the full index form.
Consequently $U_r$ is uniformly bounded for $r\ge a>0$, and has a pointwise limit $U^u$.
Its graph is the unstable Green space. The graph is invariant since propagation for fixed time $s$ sends the graph of $U_r(x)$ to that of $U_{r+s}(g^s x)$ for $r+s>0$.
For background on Green bundles see \cite{FM,GR}.

As before let $B_x(t)$ be the base map along this graph, so $B(0)=I$ and $B'=U^u(g^t x)B$ in parallel frames.
It is invertible since the image is a graph.
For a symmetric invariant Jacobi graph the polar tensor has the formula
\begin{equation}\label{eq:red}
 A(t)=B(t)\mathcal P(t),\qquad \mathcal P(t)=\int_0^t B(s)^{-1}B(s)^{-*}\,ds ,
\end{equation}
where $B^{-*}=(B^{-1})^*$ and the star denotes the metric adjoint.
In fact $2B'\mathcal P'+B\mathcal P''=0$ by symmetry of $B'B^{-1}$, and the initial data are $(0,I)$.
This formula uses only derivatives along the orbit.
The Jacobi matrix equal to $I$ at zero and zero at $-r$ is $B(t)+A(t)(U_r-U^u)$.
Evaluating at $-r$ gives
\begin{equation}\label{eq:past}
 U_r(x)-U^u(x)=
 \left(\int_0^r B_x(-s)^{-1}B_x(-s)^{-*}\,ds\right)^{-1}.
\end{equation}

The same calculation holds for any invariant symmetric graph in place of $U^u$.
For the Anosov unstable graph, \eqref{eq:5} gives $\|B_x(-s)\|\le C_0 e^{-\lambda s}$ for $s\ge0$, so \eqref{eq:past} identifies that graph with the Green graph.
If $M$ has no focal points, the length of every nonzero normal Jacobi field vanishing at one end increases away from that end.
Thus $U_r\ge0$, whence $U^u\ge0$ and $\|B_x(-s)\|\le1$.
Equation~\eqref{eq:past} now gives $0\le U_r-U^u\le I/r$, proving continuity.
This includes all nonpositively curved metrics by convexity of squared Jacobi lengths.

\subsection{Uniform control backwards}

Assume from here on that $U^u$ is continuous.
We show that, for every $\epsilon>0$,
\begin{equation}\label{eq:sub}
 \sup_x\|B_x(-t)\|=\sup_x\|B_x(t)^{-1}\|
             \le C_\epsilon e^{\epsilon t}\qquad(t\ge0).
\end{equation}
Equality of the suprema follows from the cocycle law.
Consider the dual cocycle $G_x(s)=B_x(-s)^{-*}$ over the reversed flow.
Since the inverse on the right in \eqref{eq:past} tends to zero, for every unit normal $v$ we have
\begin{equation}\label{eq:dual}
 \int_0^\infty |G_x(s)v|^2\,ds=\infty .
\end{equation}
If \eqref{eq:sub} failed, there would be $t_j\to\infty$, $x_j$ and unit $v_j$ with $|G_{x_j}(t_j)v_j|\le e^{-\epsilon t_j}$ for some $\epsilon>0$, by the least singular value formula.
Choose $s_j$ maximizing
\[
 f_j(s)=\log|G_{x_j}(s)v_j|+\epsilon s/2,\qquad 0\le s\le t_j .
\]
These functions have uniformly bounded derivatives by the bound on $U^u$.
As $f_j(s_j)\ge0$ and $f_j(t_j)\le-\epsilon t_j/2$, we have $t_j-s_j\to\infty$.
Set $y_j=g^{-s_j}x_j$ and $w_j=G_{x_j}(s_j)v_j/|G_{x_j}(s_j)v_j|$.
Maximality and the cocycle law give
\[
 |G_{y_j}(s)w_j|\le e^{-\epsilon s/2}\qquad(0\le s\le t_j-s_j).
\]
Pass to a convergent subsequence of $(y_j,w_j)$ in the unit normal bundle.
Continuity for every fixed $s$ contradicts \eqref{eq:dual} at the limit pair.
This is where continuity of the Green graph enters the growth estimate.

The growth estimate itself can fail without continuity.
On the surface of Ballmann, Brin and Burns \cite[pp.~251--252]{BBB} the two Green lines coincide along a geodesic whose forward tail has curvature $-1$.
Start at a direction $x$ on this tail.
The stable slope is $\lim_{r\to\infty}(-\coth r)=-1$, so $B_x(t)=e^{-t}$ for $t\ge0$.
Thus $B_{g^t x}(-t)=e^t$.
Even the inverse motion between distance spheres has no uniform subexponential bound there.
Indeed, for a pole at time $-r$ the forward normal factor over $[0,t]$ is $\cosh t+U_r(x)\sinh t$, which tends to $e^{-t}$ as $r\to\infty$ for each fixed $t$.
This is an obstruction to the transport estimate. It does not disprove the entropy inequality.

\subsection{The positive exponents and the polar determinant}

Call a bound subexponential in $t\ge0$ if it is at most $C_\epsilon e^{\epsilon t}$ for every $\epsilon>0$, uniformly in the other variables under consideration.
Such bounds are preserved under finite products and integration over $[0,t]$.
By \eqref{eq:sub}, $\mathcal P(t)$ is subexponentially bounded.

In Jacobi coordinates $(J,J'-U^u J)$ on the contact plane, the derivative of the flow is
\begin{equation}\label{eq:block}
 \begin{pmatrix}B(t)&0\\0&B(t)^{-*}\end{pmatrix}
 \begin{pmatrix}I&\mathcal P(t)\\0&I\end{pmatrix}.
\end{equation}
Indeed the first component follows from \eqref{eq:red} and the second from $B \mathcal P'=B^{-*}$.
The coordinate changes and their inverses are uniformly bounded.
The shear and its inverse have subexponential norm.
If $b_i$ are the singular values of $B(t)$, the norm of the $n$th exterior power of the diagonal factor is
\[
 \prod_{i=1}^n\max(b_i,b_i^{-1})
 =|\det B(t)|\prod_{i=1}^n\max(1,b_i^{-2}).
\]
The last product is subexponential by \eqref{eq:sub}.
Thus the logarithm of the exterior norm on the contact plane differs from $j_t(x)=\log|\det B_x(t)|$ by $o(t)$ uniformly.
The contact cocycle is symplectic, so the sum of its top $n$ exponents is the sum of all positive ones, including multiplicities, even when some exponents vanish.
The flow direction has exponent zero.
For a $g^\tau$-invariant probability the multiplicative ergodic theorem along the times $m\tau$ and bounded convergence now give $\int j_\tau\,d\mu=\tau D_\mu$ by additivity and invariance.
Here $|j_t|\le Ct$ by boundedness of $U^u$.

For $t\ge u\ge a$, the shape operator on the sphere of radius $u$ is $U_u(x_u)$ on normal vectors.
Put $H=U_u(x_u)-U^u(x_u)\ge0$, uniformly bounded.
Starting the Jacobi equation afresh at $u$ gives, with $s=t-u$ and the matrices on the right based at $x_u$,
\begin{equation}\label{eq:restart}
 A(t)A(u)^{-1}=B_{x_u}(s)(I+\mathcal P_{x_u}(s)H).
\end{equation}
Since $\mathcal P=\mathcal P_{x_u}(s)\ge0$, the extra determinant is $\det(I+H^{1/2}\mathcal P H^{1/2})\ge1$.
This proves \eqref{eq:9} with constant one for the Green determinant.
For the inverse use the identity
\[
 (I+\mathcal P H)^{-1}
 =I-\mathcal P H^{1/2}(I+H^{1/2}\mathcal P H^{1/2})^{-1}H^{1/2}.
\]
Its norm is at most $1+\|\mathcal P\|\|H\|$. No commutation or strict positivity is required.
By \eqref{eq:sub}, the inverse differential of the outward motion is therefore subexponentially bounded in the length of the subinterval, uniformly in its starting radius $u\ge a$.

\subsection{Completion of the proof}

The initial Hessian bound on $R_z\ge a$ follows from the uniform bound on $U_r$, $r\ge a$.
In Sections~3--4 replace the polynomial estimates by subexponential ones.
More precisely, the single tensor propagator on each subinterval has subexponential norm by \eqref{eq:restart}.
In \eqref{eq:10} induction on $k$ bounds the lower-order sources by finite products of such bounds.
Each integral in variation of constants and each sum over at most $1+t/T$ jumps still has a subexponential bound.
The same holds for \eqref{eq:12}, the derivatives of $\log W$, and then \eqref{eq:16} by the same induction on $(l,k)$.
The weight itself is subexponentially bounded on intermediate segments by the inverse differential estimate.
At the endpoint \eqref{eq:17} holds by the determinant inequality in \eqref{eq:restart}.
All spatial derivatives used in stationary phase and in the radial integral have fixed finite order once the truncation is chosen.

For each fixed $K$ a subexponential bound on $0\le t\le KL$ costs $h^{-o(1)}$.
The strict inequality $m+1-d/2>p$ still absorbs the discarded terms.
The principal estimate thus has precisely the form in Lemma~\ref{lem:transfer} with $\gamma=n/2$.
The cocycle $j$ is continuous, so the finite partition argument applies without change.
This completes the proof of Theorems~\ref{th:average} and~\ref{th:trace}.\nobreak\hfill$\square$

\paragraph{Companion material.}
The scripts test finite examples, including \eqref{eq:compare} and \eqref{eq:20}.
The Lean~4 companion proves selected results on Jacobi tensors, the restart determinant and compact cocycles with divergent dual energy. Its entropy estimates assume additional branch or cylinder bounds.
Theorems~\ref{th:main}--\ref{th:trace}, Propositions~\ref{prop:word} and~\ref{prop:opt} and Lemma~\ref{lem:transfer} are proved analytically here.

\paragraph{Author contributions and use of AI.}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean~4 formalization, verification scripting, and manuscript drafting.


\begingroup
\begin{thebibliography}{WP2}
\raggedright
\setlength{\itemsep}{4pt}

\bibitem[A]{A}
N.~Anantharaman, \doi{10.4007/annals.2008.168.435}{Entropy and the localization of eigenfunctions},
\emph{Ann. of Math.} (2) \textbf{168} (2008), no.~2, 435--475.

\bibitem[AKN]{AKN}
N.~Anantharaman, H.~Koch and S.~Nonnenmacher,
\doi{10.1007/978-90-481-2810-5_1}{Entropy of eigenfunctions},
in \emph{New Trends in Mathematical Physics}, V.~Sidoravicius (ed.), Springer, Dordrecht, 2009, 1--22.
Theorem~4 and formulas (6), (9) correspond to Theorem~2.1 and (2.3), (2.6) in \href{https://arxiv.org/abs/0704.1564}{arXiv:0704.1564}.

\bibitem[AN]{AN}
N.~Anantharaman and S.~Nonnenmacher,
\doi{10.5802/aif.2340}{Half-delocalization of eigenfunctions for the Laplacian on an Anosov manifold},
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{57} (2007), no.~7, 2465--2523.

\bibitem[AM]{AM}
R.~Assouline and M.~Mazzucchelli,
\href{https://arxiv.org/abs/2608.09668}{Klingenberg's theorem on Anosov geodesic flows},
arXiv:2608.09668 (2026).

\bibitem[Ano]{Ano}
D.~V.~Anosov,
\href{https://www.mathnet.ru/eng/tm2232}{On geodesic flows satisfying condition (U)},
\emph{Proc. Steklov Inst. Math.} \textbf{167} (1986), 1--22.

\bibitem[AR]{AR}
N.~Anantharaman and G.~Rivi\`ere,
\doi{10.2140/apde.2012.5.313}{Dispersion and controllability for the Schr\"odinger equation on negatively curved manifolds},
\emph{Anal. PDE} \textbf{5} (2012), no.~2, 313--338.

\bibitem[BBB]{BBB}
W.~Ballmann, M.~Brin and K.~Burns, \doi{10.4310/jdg/1214440852}{On surfaces with no conjugate points},
\emph{J. Differential Geom.} \textbf{25} (1987), no.~2, 249--273.

\bibitem[CD]{CD}
A.~Cohen, \href{https://calendar.math.yale.edu/event/improved-entropy-bound-compact-hyperbolic-surfaces}{An improved entropy bound for compact hyperbolic surfaces},
Yale University colloquium, December 7, 2026. Joint work with S.~Dyatlov.

\bibitem[CEG]{CEG}
D.~Chen, A.~Erchenko and A.~Gogolev,
\doi{10.5802/jep.237}{Riemannian Anosov extension and applications},
\emph{J. \'Ec. polytech. Math.} \textbf{10} (2023), 945--987.

\bibitem[CS]{CS}
Y.~Coud\`ene and B.~Schapira,
\doi{10.1007/s11856-010-0076-z}{Generic measures for hyperbolic flows on non-compact spaces},
\emph{Israel J. Math.} \textbf{179} (2010), no.~1, 157--172.

\bibitem[DJN]{DJN}
S.~Dyatlov, L.~Jin and S.~Nonnenmacher,
\doi{10.1090/jams/979}{Control of eigenfunctions on surfaces of variable curvature},
\emph{J. Amer. Math. Soc.} \textbf{35} (2022), no.~2, 361--465.

\bibitem[E]{E}
S.~Eswarathasan, \doi{10.1007/s00220-025-05467-3}{Entropy of logarithmic modes},
\emph{Comm. Math. Phys.} \textbf{406} (2025), no.~12, Paper No.~294.

\bibitem[FD]{FD}
V.~Ferrari-Dominguez, \href{https://arxiv.org/abs/2610.28026}{Half-delocalization for semiclassical measures of split higher-dimensional quantum cat maps}, arXiv:2610.28026 (2026).

\bibitem[FM]{FM}
A.~Freire and R.~Ma\~n\'e,
\doi{10.1007/BF01389360}{On the entropy of the geodesic flow in manifolds without conjugate points},
\emph{Invent. Math.} \textbf{69} (1982), no.~3, 375--392.

\bibitem[GR]{GR}
K.~Gelfert and R.~O.~Ruggiero,
\doi{10.5802/aif.3574}{Geodesic flows modeled by expansive flows: Compact surfaces without conjugate points and continuous Green bundles},
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{73} (2023), no.~6, 2605--2649.

\bibitem[N]{N}
S.~Nonnenmacher, \href{https://arxiv.org/abs/2606.12098}{Quantum ergodicity and semiclassical measures: mathematical results},
arXiv:2606.12098 (2026).

\bibitem[NZ]{NZ}
S.~Nonnenmacher and M.~Zworski,
\doi{10.1007/s11511-009-0041-z}{Quantum decay rates in chaotic scattering},
\emph{Acta Math.} \textbf{203} (2009), no.~2, 149--233.

\bibitem[PW1]{PW}
Q.~Peng and P.~Wu, \emph{A uniform gap above half entropy for quantum limits on closed hyperbolic manifolds}, Zenodo (2026), \doi{10.5281/zenodo.25679080}{doi:10.5281/zenodo.25679080}.

\bibitem[PW2]{neg}
Q.~Peng and P.~Wu, \emph{The half-Ruelle entropy bound for quantum limits in variable negative curvature}, Zenodo (2026), \doi{10.5281/zenodo.25679153}{doi:10.5281/zenodo.25679153}.

\bibitem[R1]{R1}
G.~Rivi\`ere, \doi{10.1215/00127094-2010-056}{Entropy of semiclassical measures in dimension 2},
\emph{Duke Math. J.} \textbf{155} (2010), no.~2, 271--335.

\bibitem[R2]{R2}
G.~Rivi\`ere, \doi{10.1007/s00023-010-0055-2}{Entropy of semiclassical measures for nonpositively curved surfaces},
\emph{Ann. Henri Poincar\'e} \textbf{11} (2010), no.~6, 1085--1116.

\bibitem[Ru]{Ru}
D.~Ruelle, \doi{10.1007/BF02584795}{An inequality for the entropy of differentiable maps},
\emph{Bol. Soc. Brasil. Mat.} \textbf{9} (1978), no.~1, 83--87.

\bibitem[WP1]{res}
P.~Wu and Q.~Peng, \emph{Sharp logarithmic residuals and spectral-window exclusion for zero-entropy quantum limits on hyperbolic manifolds}, Zenodo (2026), \doi{10.5281/zenodo.25673162}{doi:10.5281/zenodo.25673162}.

\bibitem[WP2]{WP}
P.~Wu and Q.~Peng, \emph{Logarithmic quasimodes and zero-entropy limits in negative curvature}, Zenodo (2026), \doi{10.5281/zenodo.25673796}{doi:10.5281/zenodo.25673796}.

\bibitem[Z]{Z}
M.~Zworski, \doi{10.1090/gsm/138}{\emph{Semiclassical Analysis}},
Graduate Studies in Mathematics \textbf{138}, American Mathematical Society, Providence, RI, 2012.
\end{thebibliography}
\endgroup
\end{document}